\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,courier,amssymb,booktabs,mathtools,microtype}
\usepackage[a4paper,textwidth=155mm,textheight=234mm,centering,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154960}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered=true,
 pdftitle={Quadratic reciprocity via orthogonal frames in three dimensions},
 pdfsubject={Orthogonal frames, auxiliary primes and the Gosset lattice}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\lo}{\langle}
\newcommand{\ro}{\rangle}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\exc}{\mathcal{S}}
\newcommand{\eps}{\epsilon}
\newcommand{\La}{\Lambda}
\newcommand{\casehead}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\title[Quadratic reciprocity via orthogonal frames]{Quadratic reciprocity via orthogonal frames\\
in three dimensions}
\author[M. Davidson]{Morley Davidson}
\address{Department of Mathematical Sciences, Kent State University, Kent, OH 44242, USA}
\email{mdavidso@kent.edu}
\date{29 December 2026}
\hypersetup{pdfauthor={Morley Davidson}}

\makeatletter
\let\manuscriptdate\@date
\let\@date\@empty
\renewcommand{\@setauthors}{%
  \begingroup
  \centering
  {\large\scshape\authors\par}
  \vskip 4pt
  {\small\manuscriptdate\par}
  \endgroup
  \vskip 12pt}
\makeatother
\begin{document}
\begin{abstract}
We prove quadratic reciprocity by asking when three perpendicular integral
vectors can have squared lengths $pq,pu,qu$. Starting from a one-sided consequence of
Cassels's ternary criterion, we show that the primes at which the
converse might fail have convergent reciprocal sum. This allows us
to choose a single auxiliary prime that serves simultaneously at
$p$ and $q$.
Both the supply of auxiliary primes and the two supplementary laws
follow from elementary arguments given here.
For a related problem of completing an odd orthogonal frame containing
a vector of squared length $pq$, the sharp uniform dimension is four.
We describe how the construction arose from an elementary proof of the
multiplicativity of Ramanujan's tau function.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}
Why should an elementary proof of the multiplicativity of Ramanujan's
tau function suggest an argument for quadratic reciprocity? In the product
\[
 \sum_{m\ge1}\tau(m)t^m=t\prod_{j\ge1}(1-t^j)^{24}
\]
the exponent $24=3\cdot8$ invites us to take eight copies of Jacobi's
cubic identity, giving the following weighted sum in suitable
coordinates on the Gosset lattice,
\begin{equation}\label{shell}
  \tau(m)=2\!\!\sum_{\substack{v\in E_8\\v^2=2m}}v_1v_2\cdots v_8,
       \qquad v^2=\ip{v}{v}.
\end{equation}
Two features of the proof of multiplicativity in \cite{D} led
us to ask how much of the argument would survive if the weight
$v_1\cdots v_8$ were omitted. The half-integral coset of $E_8$ supplies the
eight half-integer variables in Jacobi's identity, while lifting a
totally singular subspace modulo $p$ recovers a scaled copy of the
same lattice.

How can one lift at two distinct odd primes and retain both Legendre
symbols? If one vector of an orthogonal frame has squared length $pq$,
dividing that entry by $p$ leaves $q$ in the form over $\F_p$.
The same vector supplies the coefficient $p$ in the form over
$\F_q$ when we divide by $q$. The half-integral coset suggested choosing the remaining
entries so that the half-sum $w$ of the eight vectors would belong
to $E_8$ and satisfy
\begin{equation}\label{sign}
       (-1)^{w^2}=(-1)^{(p-1)(q-1)/4}\leg{q}{p}\leg{p}{q}.
\end{equation}
Since every squared length in the Gosset lattice is even, this
identity would give quadratic reciprocity.

The squared length of the frame sum modulo eight already determines
the sign in \eqref{sign}. We first reduced the dimension to five by
choosing the auxiliary entries separately at the two primes and then
shortening the longer lists. Sharing a single auxiliary factor $u$
between the primes leads to the three squared lengths
\begin{equation}\label{triangle}
                         pq,\qquad pu,\qquad qu .
\end{equation}
For a locally admissible triple, the frame sum forces $p,q,u$ to
be congruent modulo four. This is the positive ternary criterion of
Cassels \cite[pp.~100--102]{C}, which Rogers used to prove reciprocity
\cite[\S3, II and the discussion following (3.5)]{R}.

Rogers first settles the case of two primes congruent to $1$ modulo
four and uses a least counterexample in the mixed case. We can dispense with the least counterexample by treating pairs of
primes congruent to $3$ modulo four first.
The key is a divisor count that bounds the reciprocal sum of the
possible exceptions to the converse of a one-sided implication
between quadratic characters. We can therefore
choose the auxiliary prime outside that set while prescribing three
signs, and retain $pq$ in every final contradiction.

The argument in Section~\ref{main} requires only three dimensions
because a contradiction suffices to exclude each incorrect sign. If we also require an admissible odd
frame containing $pq$ for every pair, the least uniform dimension is
four (Theorem~\ref{optimal}). Section~\ref{five} gives the earlier
five-dimensional proof, which needs a weaker assertion about primes.
We include the second supplement in Section~\ref{two} and prove the
auxiliary estimates by elementary counting in Section~\ref{counts}.

Rademacher and Grosswald \cite[pp.~8--13, 34--35]{RG} give a different
three-dimensional argument by counting lattice points in a rectangular
box divided into three pyramids. The count yields the reciprocity
law for Dedekind sums, from which they deduce quadratic reciprocity
for the Jacobi symbol.

Only after the lower-dimensional arguments were in place did we
consider the Leech lattice. Section~\ref{gosset} gives a direct
realization of the sign using a word of weight twelve in the Golay
code. A symmetry of order three also places both the half-sum
in \eqref{sign} and the weighted shells in \eqref{shell} in the same
fixed sublattice of the Leech lattice.

\section{Lifting an orthogonal frame}\label{liftsec}

We work with positive definite lattices and take the determinant
of a lattice to be the Gram determinant of a lattice basis. We call the lattice integral if all its pairings are
integers, and unimodular if it is integral with determinant one.
We say that a vector $c$ of an integral lattice $M$ is
\emph{characteristic} if
$\ip{c}{v}\equiv v^2\pmod2$ for every $v\in M$.

\begin{lemma}\label{half}
Every positive definite integral unimodular lattice of rank $n\le5$
has an orthonormal lattice basis, and every characteristic vector
$c$ in such a lattice satisfies $c^2\equiv n\pmod8$.
\end{lemma}
\begin{proof}
For a lattice $M$ of positive rank write $\mu$ for the least
squared length of a nonzero vector in $M$. A shortest nonzero vector $v$ is primitive and
therefore extends to an integral basis whose remaining vectors
project onto a basis of a lattice of determinant $\det(M)/\mu$ in
$v^\perp$.
Every nonzero projection has a lift whose component along $v$ has
length at most $\|v\|/2$, by subtracting a nearest multiple of $v$.
The projected lattice therefore has minimum squared length at least
$3\mu/4$, so iteration of this argument of Hermite \cite{M} in
the unimodular case gives
\[
 1=\det M\ge\mu^n(3/4)^{n(n-1)/2},\qquad
 \mu\le(4/3)^{(n-1)/2}\le16/9<2 .
\]
Integrality now supplies a unit vector $e$, which splits off
orthogonally since $x-\ip{x}{e}e\in M$ for every $x\in M$.
Repeating the argument on its unimodular complement gives the
required basis. Testing the basis vectors shows that each coordinate
of $c$ is odd, so its square is $1$ modulo eight.
\end{proof}

Let $d=(d_1,\ldots,d_n)$ be a list of positive odd squarefree
integers, allowing repetitions and entries equal to one. For each
prime $\ell$ dividing their product put
\[
 I_\ell=\{i:\ell\mid d_i\},\qquad
 f_\ell(X)=\sum_{i\in I_\ell}\frac{d_i}{\ell}X_i^2
                         \quad\text{over }\F_\ell ,
\]
where each coefficient denotes the integer quotient reduced modulo
$\ell$.
Call $d$ \emph{admissible} if every $f_\ell$ vanishes identically
on a subspace $W_\ell$ of dimension $|I_\ell|/2$. In particular,
each prime occurs in an even number of entries.

\begin{proposition}\label{frame}
Every admissible list of length $n\le5$ occurs as the squared
lengths of perpendicular vectors in $\Z^n$ whose sum is
characteristic. Consequently the excess of the squared lengths over
those of an orthonormal basis satisfies
\begin{equation}\label{ex}
                     E(d)=\sum_i(d_i-1)\equiv0\pmod8 .
\end{equation}
\end{proposition}
\begin{proof}
Given a Euclidean orthogonal basis $v_1,\ldots,v_n$ with $v_i^2=d_i$,
form $M$ by adjoining to $A=\sum_i\Z v_i$ all vectors of the form
\[
      \frac1\ell\sum_{i\in I_\ell}x_i v_i,\qquad
               (x_i\bmod\ell)_{i\in I_\ell}\in W_\ell .
\]
These vectors pair integrally with $A$ and, by polarization over
$\F_\ell$, with one another at the same prime. For distinct primes
the product of the denominators divides every squared length common
to the two sums. At a fixed prime, reduction of the numerator
identifies the subgroup of lifts modulo $A$ with $W_\ell$.
These subgroups have pairwise coprime orders, so their sum is direct
and the index $h=[M:A]$ satisfies
\[
         h^2=\prod_\ell\ell^{|I_\ell|}=\prod_i d_i=\det A .
\]
Since adjoining the lifts divides the Gram determinant by $h^2$,
the resulting lattice is unimodular and it remains to check that
$c=\sum_i v_i$ is characteristic.
On $A$ this follows because every integer agrees with its square
modulo two, and for $x\in M$ we can apply that congruence to
$hx$ and cancel the odd index.
Since $c^2=\sum_i d_i$, the result follows from the two assertions
of Lemma~\ref{half}.
\end{proof}

For a general version of the characteristic congruence and a
reciprocity formula for quadratic forms, see van der Blij \cite[(7) and Theorem~3]{V}.

\section{The ternary test and the exceptional primes}\label{test}

For each odd prime $\ell$ let $\chi_\ell(a)=\leg{a}{\ell}$, with
value zero on multiples of $\ell$, and put $s_\ell=\chi_\ell(-1)$.
By Fermat's theorem the nonzero squares exhaust the roots
of $X^{(\ell-1)/2}-1$, which gives Euler's criterion and the first
supplement $s_\ell=(-1)^{(\ell-1)/2}$.

Throughout the rest of the argument, $p,q$ denote distinct odd
primes and we abbreviate their two symbols by $x=\chi_p(q)$ and
$y=\chi_q(p)$. For any positive odd squarefree integer $u$ coprime to $pq$,
including $u=1$, denote the list in \eqref{triangle} by $T_u$. Over a field of odd prime order the
binary diagonal form $\lo a,b\ro$ with $ab\ne0$ has a singular
line precisely when $-ab$ is a square. At a prime $t\mid u$ the
common factor $u/t$ cancels from this test, so $T_u$ is admissible
if and only if
\begin{equation}\label{test3}
 \chi_p(u)=s_p x,\qquad\chi_q(u)=s_q y,\qquad
          \chi_t(pq)=s_t\quad(t\mid u,\ t\ \text{prime}).
\end{equation}
Changing any of $p,q,u$ by four changes the excess by a multiple
of eight, so replacing each by its representative $1$ or $-1$ modulo
four gives
\begin{equation}\label{parity}
 E(T_u)=pq+pu+qu-3\equiv
 \begin{cases}
  0 & p\equiv q\equiv u\pmod4,\\
  4 & \text{otherwise}
 \end{cases}\pmod8 .
\end{equation}
Whenever the local conditions in \eqref{test3} hold, the
characteristic congruence in Proposition~\ref{frame} therefore forces the first alternative,
independently of the number of prime divisors of $u$.

For $u=1$ the two conditions $\chi_p(-q)=\chi_q(-p)=1$ are
therefore incompatible as soon as one prime is $3$ modulo four.
In particular, for any fixed prime $p\equiv3\pmod4$ and every other
odd prime $\ell$,
\begin{equation}\label{one}
     \chi_\ell(-p)=1\quad\Longrightarrow\quad\chi_p(\ell)=1 .
\end{equation}
Indeed, a failure of the conclusion would give $\chi_p(-\ell)=1$,
the other half of the forbidden pair. To reverse this implication
at selected auxiliary primes we shall need the following two counts.

\begin{lemma}\label{count}
Fix a nonzero nonsquare integer $D$ and a positive multiple $m$
of $2|D|$. For each positive integer $n$ let $R_D(n)$ count the
roots of $z^2\equiv D\pmod n$ if $(n,m)=1$, with $R_D(n)=0$ otherwise. The sum of these root counts over all positive integers up to $X$
satisfies
\begin{equation}\label{roots}
                      \sum_{n\le X}R_D(n)\asymp_{D,m}X .
\end{equation}
Moreover, for distinct positive primes $a,b$ and any three signs
$\eta_0,\eta_1,\eta_2$, the primes $r$ with the indicated signs satisfy
\begin{equation}\label{choose}
 \sum_{\substack{r\le X,\ r\nmid 2ab\\
 (s_r,\chi_r(a),\chi_r(b))=(\eta_0,\eta_1,\eta_2)}}\frac1r
             =\frac18\log\log X+O_{a,b}(1).
\end{equation}
\end{lemma}

Section~\ref{counts} proves both estimates independently of the
lattice argument. Since the auxiliary prime occurs in the denominator of each symbol
in \eqref{choose}, prescribing its residue class modulo $4ab$ would
leave the very interchange we wish to justify.
Rogers \cite[(2.4)]{R} obtains a stronger estimate with weight
$(\log r)/r$ from a result of Selberg.

For $p\equiv3\pmod4$, let $\exc_p$ be the set of odd primes
$\ell\ne p$ for which $\chi_p(\ell)\ne\chi_\ell(-p)$.
The point of \eqref{one} is that every discrepancy has the
same direction, namely $\chi_p(\ell)=1$ and $\chi_\ell(-p)=-1$.

\begin{lemma}\label{thin}
For each fixed prime $p\equiv3\pmod4$, the sum of $1/r$ over the
primes $r\in\exc_p$ converges.
\end{lemma}
\begin{proof}
The multiplicative function $A(n)=\sum_{d\mid n}\chi_p(d)$
has nonnegative values, as one sees from the prime-power factors
$\sum_{i=0}^j\chi_p(\ell)^i$.
On interchanging the order of summation and using the vanishing
of the character sum over each complete period, we obtain
\[
  \sum_{n\le X}A(n)=\sum_{k\le X}\sum_{d\le X/k}\chi_p(d)\le pX .
\]
We compare this sum with the count in \eqref{roots} for $D=-p$
and $m=2p$. Whenever $R_{-p}(n)>0$,
every prime $\ell\mid n$ has $\chi_\ell(-p)=1$, hence
$\chi_p(\ell)=1$ by \eqref{one}, so $n$ has no prime factor in $\exc_p$. Each prime power in $n$ contributes two roots
by unique lifting of the simple roots, while its factor in $A(n)$
is at least two. The Chinese remainder theorem thus gives
$A(n)\ge R_{-p}(n)$ for every positive integer $n$.

If $r\in\exc_p$ and $R_{-p}(n)>0$, then $A(rn)=2A(n)$ and $r$ is the
unique exceptional prime divisor of $rn$. Consequently all such
products are distinct as the pair $(r,n)$ varies. For a finite
nonempty subset $B$ of $\exc_p$, take $X$ sufficiently large for
the lower bound in \eqref{roots} to hold at every $X/r$ with $r\in B$.
The disjointness just proved gives
\[
 pX\ \ge\ 2\sum_{r\in B}\sum_{n\le X/r}R_{-p}(n)
          \ \ge\ 2c_p X\sum_{r\in B}\frac1r,
\]
where the positive constant $c_p$ is independent of $B$.
Cancelling $X$ leaves a uniform bound for all finite subsums of
the series in the lemma.
\end{proof}

\section{Quadratic reciprocity in three dimensions}\label{main}

For every choice of the three signs in \eqref{choose}, the
reciprocal sum diverges even after removing any finite union of the
exceptional sets of Lemma~\ref{thin}. This is precisely
the freedom we need in choosing the first auxiliary prime.

\begin{theorem}\label{law}
For distinct odd primes $p$ and $q$ the two Legendre symbols satisfy
\[
       \leg{q}{p}\leg{p}{q}=(-1)^{(p-1)(q-1)/4}.
\]
\end{theorem}
\begin{proof}
We treat the three possibilities for the residues of $p,q$ modulo
four in an order that allows each case to use the preceding ones.

\casehead{Both primes congruent to three}
Apply \eqref{choose} to select a prime $r$ outside $\exc_p\cup\exc_q$
with the three prescribed signs
\[
                  s_r=xy,\qquad\chi_r(p)=-y,\qquad\chi_r(q)=-x.
\]
The choice of $r$ outside the two exceptional sets justifies
both interchanges in the calculation
\[
 \chi_p(r)=\chi_r(-p)=(xy)(-y)=-x,\qquad
 \chi_q(r)=\chi_r(-q)=(xy)(-x)=-y .
\]
Since $\chi_r(pq)=xy=s_r$, all three conditions in \eqref{test3}
hold for $T_r$, and equations \eqref{ex} and \eqref{parity} force
$r\equiv3\pmod4$, whence $xy=s_r=-1$ as required.

\casehead{One prime in each class}
After ordering the primes so that $p\equiv1$ and $q\equiv3\pmod4$,
we can exclude $(x,y)=(1,-1)$ immediately, since it makes $T_1$
admissible in contradiction to \eqref{parity}. To exclude the opposite
discrepancy $(x,y)=(-1,1)$, use \eqref{choose} to select a prime
$r\equiv3\pmod4$ with $\chi_r(p)=-1$ and $\chi_r(q)=1$.
The contrapositive of \eqref{one}, with $r$ as the fixed prime,
gives $\chi_p(-r)=-1$ and hence $\chi_p(r)=-1$.
The first case gives $\chi_q(r)=-1$, since $q$ and $r$ are both
$3$ modulo four. Now $\chi_r(pq)=-1$, so the admissibility of $T_r$ again contradicts
\eqref{parity} and the two symbols must agree.

\casehead{Both primes congruent to one}
If $x=-y$, use the same prime estimate to choose $r\equiv3\pmod4$
with $\chi_r(p)=x$ and $\chi_r(q)=y$. The mixed case gives $\chi_p(r)=x$ and $\chi_q(r)=y$, while
$\chi_r(pq)=-1=s_r$, so the resulting admissible triple $T_r$
contradicts \eqref{parity} and completes the proof.
\end{proof}

We used Proposition~\ref{frame} only in rank three and retained
$pq$ in every final test. For every $p\equiv3\pmod4$, the theorem now gives
$\chi_p(\ell)=\chi_\ell(-p)$ at every other odd prime $\ell$, so
all the exceptional sets used in the proof are in fact empty.
In rank two, admissibility and squarefreeness force the two entries
to coincide, leaving only a test of $-1$ at each prime.

\section{Completing a frame containing a prescribed entry}\label{completion}

A contradiction requires a frame only under the hypothesis that the
sign is wrong. We now ask for an admissible list containing $pq$
for every actual pair of primes, with all entries distinct.

\begin{theorem}\label{optimal}
Among admissible lists of distinct positive odd squarefree integers
containing $pq$, the minimum length is three when $p\equiv q\pmod4$
and four otherwise. Four is also the least uniform bound if
repetitions are allowed.
\end{theorem}
\begin{proof}
The rank-two observation excludes lists of distinct entries of
length at most two. In $\Z^3$ a vector of squared length $3$ modulo four has three odd
coordinates, so every integral vector perpendicular to it has even
coordinate sum and hence even squared length.
For a mixed pair, Proposition~\ref{frame} therefore excludes any
admissible list of length at most three, after adjoining unit
entries if necessary.

For two primes congruent to three, take the triple $T_r$ constructed
in the first case of Theorem~\ref{law}. When both primes are congruent to one and $x=y=1$, the list $T_1$
already satisfies all the local conditions. For the other choice
$x=y=-1$, select two distinct primes $a,b\equiv3\pmod4$ such that
\[
 (\chi_a(p),\chi_a(q))=(1,-1),\qquad
 (\chi_b(p),\chi_b(q))=(-1,1).
\]
The mixed case gives $\chi_p(ab)=\chi_q(ab)=-1$, while
multiplying each prescribed pair yields $\chi_a(pq)=\chi_b(pq)=-1$,
so that all the tests for $T_{ab}$ hold.

For a mixed pair with $p\equiv1$ and $q\equiv3\pmod4$, choose two
distinct primes $r,s\equiv3\pmod4$ with
$\chi_r(p)=\chi_s(p)=-1$ and $\chi_r(q)=\chi_s(q)=1$. As in the mixed case of
Theorem~\ref{law}, the first case and \eqref{one} alone give
\[
              \chi_p(r)=\chi_p(s)=\chi_q(r)=\chi_q(s)=-1.
\]
Writing $m=rs$, we display the two constructions alongside the
two sign choices already excluded in that proof.
\[
\renewcommand{\arraystretch}{1.18}
\begin{array}{c@{\qquad}cccc}
 \toprule
 (x,y)&(1,-1)&(-1,1)&(-1,-1)&(1,1)\\
 \midrule
 d&T_1&T_r&(pq,pr,q,r)&(pq,pqm,q,qm)\\
 E(d)\bmod8&4&4&0&0\\
 \bottomrule
\end{array}
\]
In the third column $\lo q,r\ro$ splits at $p$, and $\lo p,1\ro$
splits at both $q$ and $r$. In the last column $\lo q,qm\ro$ splits
at $p$, while at $r$ and $s$ the tests reduce to $-p$ being a square.
At $q$ we can absorb the square factor $m$ into the corresponding
variables, giving $\lo p,pm,1,m\ro\simeq\lo p,p,1,1\ro$.

Over any odd prime field, the form $\lo1,1,b,b\ro$ has a totally
singular plane for every nonzero $b$. Indeed the sets of values of
$u^2$ and $-b-v^2$ each contain more than half the field.
For any solution of $u^2+v^2=-b$, the desired plane is spanned
by the two independent vectors
$(u,v,1,0)$ and $(-v,u,0,1)$. The quaternary excesses $(p+1)(q+r)-4$ and $q(p+1)(1+m)-4$ are
both divisible by eight because $p,m\equiv1$ and $q,r\equiv3\pmod4$.
The entries in each of the constructed lists are distinct, as required.
\end{proof}

To compare these constructions, write $\eps(t)=(1-t)/2$ for a
sign $t$. At each stage of the ternary proof the lists just described, including the lists for
the hypothetical wrong signs, give
\begin{equation}\label{encoding}
 E(d)\equiv(p-1)(q-1)+4\big(\eps(x)+\eps(y)\big)\pmod8 .
\end{equation}
For two primes congruent to three, the relation $s_r=xy$ determines
which of the two residues occurs in \eqref{parity}. For two primes congruent to one, $u$ is $1$ modulo
four for equal signs and $3$ modulo four for opposite signs.
The displayed table supplies the remaining case of \eqref{encoding}.

For example, taking $p=5$, $q=3$ and $r=23$ in the third column
leads to the integral frame formed by the columns of
\[
 B=\begin{pmatrix}
 3&-1&0&-3\\
 2& 1&-1&3\\
 1& 8&1&1\\
 1&-7&1&2
 \end{pmatrix},
 \qquad B^{\mathsf T}B=\operatorname{diag}(15,115,3,23).
\]
The sum of the four columns is the characteristic vector
$(-1,5,11,-3)$ of squared length $156$.
Even if companions of even squared length were allowed, this pair
would still rule out a uniform construction in $\Z^3$, since three
squares cannot sum to $7$ modulo eight.

\section{A second proof with separate auxiliary entries}\label{five}

The five-dimensional argument needs only the following special case
of the auxiliary prime lemma. For each prime $p\equiv1\pmod4$ we can
choose a prime $r\equiv3\pmod4$ outside any finite set with
$\chi_r(-p)=1$. To obtain this from \eqref{choose}, take $a=p$, $b=2$ and prescribe
$s_r=\chi_r(p)=-1$, leaving the last sign free. Since $\chi_r(p)=-1$, the contrapositive of \eqref{one} now tells
us that $r$ is a nonsquare modulo $p$.
This observation uses only the test $T_1$, so the argument below
is independent of Lemma~\ref{thin} and Theorem~\ref{law}.

Beginning with the single entry $pq$, append a list $B_p(q)$
chosen from the following table, and then append $B_q(p)$ with
the roles reversed. Each auxiliary prime is chosen as above,
avoiding all other primes in the construction.
\[
\renewcommand{\arraystretch}{1.18}
\begin{array}{@{}lcc@{}}
\toprule
 \text{Condition}& B_p(q)& f_p\\
\midrule
 \chi_p(-q)=1&(p)&\lo q,1\ro\\
 \chi_p(-q)=-1,\quad p\equiv3\pmod4&(p,p,p)&\lo q,1,1,1\ro\\
 \chi_p(-q)=-1,\quad p\equiv1\pmod4&(r,pr)&\lo q,r\ro\\
\bottomrule
\end{array}
\]
The first row gives a singular line by the binary test, while
the second admits the plane constructed in Theorem~\ref{optimal}
because $q$ is a square modulo $p$.
In the third row $q$ and $r$ are nonsquares at $p$, making
$-qr$ a square there. The new form $\lo1,p\ro$ at $r$ splits
by the choice of the auxiliary prime.

Let $D_p(q)$ be the sum of $d_i-1$ over the appended entries
in $B_p(q)$. Compared with the first row, the next two rows add
$2(p-1)$ and $(r-1)(p+1)$ respectively, each congruent to four
modulo eight under its row condition. Thus in all three rows the contribution of the appended entries
satisfies
\[
  D_p(q)\equiv p-1+4\eps(\chi_p(-q))
       \equiv -(p-1)+4\eps(x)\pmod8,
\]
where the last step uses $\eps(s_p x)\equiv(p-1)/2+\eps(x)\pmod2$.
Adding $pq-1$, $D_p(q)$ and $D_q(p)$ now gives \eqref{encoding}
without any prior restriction on the two signs.

In the two cases requiring more than five entries, we can shorten
the list while preserving admissibility and the excess modulo eight.

\casehead{Two triples}
Replacing the seven entries by $(pq,pq,pq,p,q)$ makes all four
coefficients at each prime squares, so both forms have singular
planes. The excess changes by $2(p-1)(q-1)$,
which is divisible by eight.

\casehead{One triple and one pair}
When $B_q(p)=(q,q,q)$ and $B_p(q)=(r,pr)$, replace the six
entries by the following list of five,
\[
                            (pq,pq,p,qr,pqr).
\]
At $p$ the form $\lo q,q,1,qr\ro$ is a sum of two split binary
forms since $-1$ and $qr$ are squares there. At $q$ the form
$\lo p,p,r,pr\ro$ is equivalent to $\lo1,1,r,r\ro$, because $p$
is a square at $q$. At $r$ the binary test for $\lo q,pq\ro$ reduces to the condition
$\chi_r(-p)=1$ used to select $r$. Subtracting the original excess
from that of the shortened list gives
\[
 2(p-1)+(q-1)\big((p+1)(r+1)-4\big)\equiv0\pmod8
\]
because $p\equiv1\pmod4$ and $q,r$ are odd.

Since Proposition~\ref{frame} now gives $8\mid E(d)$ in every case,
dividing \eqref{encoding} by four and reducing modulo two proves
Theorem~\ref{law} a second time.

To see why the first replacement requires five entries drawn from
$1,p,q,pq$, consider the formal sign assignment $x=y=1$ when
$p,q\equiv3\pmod4$. A binary test fails at either prime since both coefficients would
be squares, so a list of length at most four would have to consist
of four copies of $pq$.
Their excess is zero modulo eight, whereas \eqref{encoding} requires
four in this case. The five entries in the first replacement achieve the required
residue, proving sharpness for this restricted test of a hypothetical
sign assignment.

\section{The supplementary law for two}\label{two}

We finish the arithmetic argument by deriving the second supplement
\[
                         \chi_p(2)=(-1)^{(p^2-1)/8}.
\]
When $p\equiv1\pmod4$, we can take $i^2=-1$ in $\F_p$ and
apply Euler's criterion to the identity $(1+i)^2=2i$ to obtain $\chi_p(2)=\chi_p(i)=(-1)^{(p-1)/4}$, as required.

For a prime $p\equiv3\pmod4$, put $t=\chi_p(-2)$ and use
\eqref{choose} to select an auxiliary prime $r\equiv1\pmod4$ with
$\chi_r(2)=\chi_r(p)=t$. By the mixed case of reciprocity we have $\chi_p(r)=t$, so
both square conditions $\chi_p(-2r)=\chi_r(-2p)=1$ hold.

Start with perpendicular vectors $u,v,z$ of squared lengths
$2p,2r,pr$, and adjoin $b=(u+v)/2$. Since $b^2=(p+r)/2$ is even
and $\ip{u}{b}=p$, the lattice on $u,b$ is even of determinant
$pr$. Adjoining the perpendicular vector $z$ gives determinant
$(pr)^2$ and makes $z$ a characteristic vector.

Using the two square conditions above, choose nontrivial solutions
of the congruences in the first column and adjoin the vectors
in the second column to the lattice on $u,b,z$.
\[
 \begin{array}{ll}
 2A^2+rB^2\equiv0\pmod p & (Au+Bz)/p,\\
 2C^2+pD^2\equiv0\pmod r & (Cv+Dz)/r .
 \end{array}
\]
The congruences ensure integral squared lengths, and the new vectors
pair with $b$ to give $A,C$ and with one another to give $BD$.
Their pairings with $u$ and $z$ are also integral, as is seen by
using $u^2=2p$, $z^2=pr$ and the original orthogonality.
Since $v=2b-u$ and $B,D$ are units at their respective primes,
their orders modulo the original lattice are $p,r$.
The resulting integral lattice is therefore unimodular, and the
odd index preserves the characteristic property of $z$.

By Lemma~\ref{half} we have $pr=z^2\equiv3\pmod8$, so the two
possibilities $p\equiv3,7\pmod8$ give $r\equiv1,5\pmod8$,
respectively.
The case already proved for $r$ gives $t=\chi_r(2)=1,-1$
respectively, and $\chi_p(2)=-t$ completes the proof.
\section{The auxiliary prime estimates}\label{counts}
We give an elementary proof of Lemma~\ref{count} by estimating root
counts and then passing to finite Euler products. The use of the
two signs of $D$ is related to the Legendre--Teege argument
discussed by Villarino \cite[\S\S7--10]{T}. For an odd
prime $\ell\nmid m$ a root of $z^2\equiv D\pmod{\ell^j}$ is a unit
and lifts uniquely one step by adding $h\ell^j$ since $2z$ is invertible
modulo $\ell$. Thus $R_D$ is multiplicative by the Chinese remainder
theorem, with $R_D(1)=1$ and, for $j\ge1$,
\[
 R_D(\ell^j)=
 \begin{cases} 1+\chi_\ell(D)&\ell\nmid m,\\0&\ell\mid m.\end{cases}
\]

\subsection{Counting roots from above}
For each root $z$ counted at $n\le X$, two pairs $(i,j)$ in
$0\le i,j\le\lfloor\sqrt n\rfloor$ give the same residue $i-zj\bmod n$.
Writing $(u,v)$ for their nonzero difference gives the simultaneous conditions
\[
 u\equiv zv\pmod n,\qquad
 |u|,|v|\le\sqrt n,\qquad u^2-Dv^2=kn,\qquad 0<|k|\le 1+|D|.
\]
Since the nonsquare hypothesis rules out $k=0$, each of the
$O_D(X)$ possible triples $(u,v,k)$ determines $n$. To bound the multiplicity of a given triple, suppose that
two roots $z,z'$ give rise to it. At every prime power $\ell^j\Vert n$ we have
$z'\equiv z$ or $z'\equiv-z\pmod{\ell^j}$, since $\ell$ cannot divide
both $z'-z$ and $z'+z$. In the latter case the congruences $u\equiv zv\equiv z'v$
imply that $\ell^j$ divides both $u$ and $v$.
In particular $\ell^{2j}\mid kn$, which forces $\ell^j\mid k$
because $\ell^j$ is the exact power dividing $n$.
Multiplying the divisibilities $\ell^j\mid k(z-z')$ over the prime
powers gives $n\mid k(z-z')$, which leaves at most $(n,k)\le1+|D|$
possible roots per triple.

\subsection{Counting roots from below}
To treat both signs of $D$ at once we take a narrow rectangle,
with parameters
\[
 K=4m(1+|D|),\qquad Y=\lfloor\sqrt{X/5}\rfloor,
 \qquad \rho=\varphi(m)/m .
\]
Consider the pairs $Y<u\le2Y$ and $1\le v\le Y/K$ subject to
$(u,m)=(u,v)=1$.
Counting by residue classes modulo $m$ gives $\rho Y^2/K+O_{D,m}(Y)$
pairs before we impose the second coprimality condition.
Any common divisor $d>1$ is coprime to $m$, so the discarded pairs
number at most
\[
 \sum_{\substack{2\le d\le Y/K\\(d,m)=1}}
    \left(\rho\,\frac Yd+O_m(1)\right)\frac{Y}{Kd}
 \ \le\ \frac{3\rho Y^2}{4K}+O_{D,m}(Y\log Y),
\]
since $\sum_{d\ge2}d^{-2}\le1/4+\sum_{d\ge3}1/(d(d-1))=3/4$.
Because the error term is of smaller order than $Y^2$, the number
of remaining pairs is $\gg_{D,m}X$ for all sufficiently large $X$.

On putting $n=u^2-Dm^2v^2$, the choice of $K$ and the coprimality
conditions give
\[
   15Y^2/16\le n\le65Y^2/16\le X,\qquad (n,mv)=1.
\]
The coprimality in this display allows us to invert $mv$ modulo
$n$ and obtain a root $z\equiv u/(mv)\pmod n$ counted by $R_D(n)$. Two pairs giving the same $(n,z)$ would satisfy
$n\mid uv'-u'v$, although $|uv'-u'v|\le2Y^2/K<n$.
Hence the fractions agree and primitivity makes the pairs identical,
proving the lower bound in \eqref{roots} for either sign of $D$.

\subsection{Passing to primes}
For either of the functions $F=R_D$ and $F=1$ we now have
$A_F(X)=\sum_{n\le X}F(n)\asymp X$, so partial summation yields
the corresponding estimates with weight $1/n$,

\[
 \sum_{n\le z}\frac{F(n)}{n}=\frac{A_F(z)}z+
          \int_1^z\frac{A_F(t)}{t^2}\,dt\asymp\log z .
\] We pass to primes
using only the size of these sums, without needing their leading
constants.

For each prime $\ell$ the value $f_\ell=F(\ell^j)$ is independent
of $j\ge1$ and lies between zero and two. For $z\ge2$ the finite product over primes can be written as
\[
 H_F(z)=\prod_{\ell\le z}\left(1+\frac{f_\ell}{\ell-1}\right)
   =\sum_{\substack{n\ge1\\ \ell\mid n\,\Rightarrow\,\ell\le z}}
         \frac{F(n)}n ,
\]
where the sum extends over positive integers whose prime factors
are at most $z$. Since this includes every positive integer up to
$z$, partial summation gives $H_F(z)\gg\log z$.
For the reverse inequality divide the summands by $H_F(z)$ to
obtain probability weights with respect to which the mean of
$\log n$ is at most
\[
 \sum_{\ell\le z}\log\ell\sum_{j\ge1}\frac{2j}{\ell^j}
 =\sum_{\ell\le z}\frac{2\ell\log\ell}{(\ell-1)^2}
 \le8\sum_{\ell\le z}\frac{\log\ell}{\ell}
 \le16\log z.
\]
Indeed, the other local factors cancel in the mean of each prime exponent,
and $\log(\lfloor z\rfloor!)\ge\sum_{\ell\le z}\lfloor z/\ell\rfloor
\log\ell\ge(z/2)\sum_{\ell\le z}(\log\ell)/\ell$. Since $\log n>32\log z$ on the tail $n>z^{32}$, at most half
the weight lies there, whence
$H_F(z)\le2\sum_{n\le z^{32}}F(n)/n\ll\log z$.

On taking logarithms we may replace every local contribution
by $f_\ell/\ell$ at a total cost of $O(\sum_\ell\ell^{-2})$, obtaining
$\sum_{\ell\le z}f_\ell/\ell=\log\log z+O(1)$. Subtracting the result for the constant function from that for
$R_D$ and absorbing the finitely many primes dividing $m$ gives
\[
             \sum_{\substack{\ell\le z\\\ell\nmid m}}
                    \frac{\chi_\ell(D)}{\ell}=O_{D,m}(1).
\]
Finally, for $r\nmid 2ab$ the indicator of the requested signs is
\[
 \tfrac18(1+\eta_0\chi_r(-1))(1+\eta_1\chi_r(a))(1+\eta_2\chi_r(b)).
\]
The seven nonconstant terms involve the nonsquares $-1,\pm a,\pm b,\pm ab$,
to each of which the last estimate applies with $m=2ab$.
Only the constant term contributes to the coefficient of $\log\log X$,
proving \eqref{choose} even when one of the primes is two.

\section{The Gosset and Leech lattices}\label{gosset}

We return to the half-sum that suggested the original construction.
For a frame in Section~\ref{completion} or Section~\ref{five}, append
unit axes to reach dimension eight and write $c$ for the sum of
the eight vectors. Since $c$ is characteristic in $\Z^8$, its coordinates are odd
and we can orient the axes so that each is $1$ modulo four.
In these coordinates the half-sum $w=c/2$ differs from
$h=(1/2,\ldots,1/2)$ by a vector with even coordinates.
Writing $D_8$ for the vectors of $\Z^8$ with even coordinate sum,
we have
\[
     w\in h+D_8\subset E_8=D_8\cup(h+D_8),\qquad
     4w^2=8+E(d).
\]
Substituting the last identity into \eqref{encoding} yields the
sign formula \eqref{sign} from the introduction.
The frame itself belongs to the odd lattice $\Z^8$, while its
half-sum lies in the coset that supplies the half-integer variables
in the proof of \eqref{shell}. Evenness on this coset follows
immediately from $h^2=2$ and the definition of $D_8$.

\subsection{A frame in the Leech lattice}
There is also a direct way to realize the sign using the Leech
lattice $\La$, normalized to have minimum squared length four.
Choose a word $D$ of weight twelve in the extended binary Golay code
and pair its positions $a_j$ with the positions $b_j$ of the complement.
For each of the twelve pairs of positions define
\[
 f_{2j-1}=\sqrt2(e_{a_j}+e_{b_j}),\qquad
 f_{2j}=\sqrt2(e_{a_j}-e_{b_j}).
\]
These are perpendicular Leech vectors of squared length four,
and their quarter-sum also belongs to the lattice,
\[
                    \frac14\sum_i f_i
             =\frac{2}{\sqrt8}\sum_{a\in D}e_a\in\La.
\]
Indeed, the Golay description \cite[(5.12)]{W} admits $A/\sqrt8$
for $A\in(2\Z)^{24}$ when $\sum A_i\equiv0\pmod8$ and the positions
with $A_i\equiv2\pmod4$ form a codeword. The individual $f_i$ give
the empty word and the quarter-sum gives $D$, with numerator sum $24$.

Appending sixteen further unit coordinates to $c$ gives a vector
$C$ with every coordinate congruent to one modulo four, so
the vector
\[
                  z=\frac14\sum_i C_i f_i\in\La
           \qquad\text{satisfies}\qquad z^2=6+E(d)/4 .
\]
Thus the evenness of $\La$ supplies the congruence $8\mid E(d)$
directly, with no change to the arithmetic argument.

For instance, the frame with first squared length $15$ at the end
of Section~\ref{completion} has excess $152$. In eight dimensions its
half-sum has squared length $40$, whereas the vector just constructed
in twenty-four dimensions has squared length $44$.

\subsection{A common fixed lattice}
A second observation relates the sign and the weighted shells
simultaneously. For an automorphism $g$ of the Golay code permuting
the coordinates in eight cycles of length three, the fixed lattice
$\La^g$ is isometric to $\sqrt3\,E_8$ \cite{S}. Choosing an isometry $J:\sqrt3\,E_8\longrightarrow\La^g$ and
putting $\iota(v)=J(\sqrt3\,v)$ on the Gosset lattice, we see that
the odd multiplier preserves the sign in \eqref{sign}, since
\[
            (-1)^{\iota(w)^2}=(-1)^{3w^2}=(-1)^{w^2}.
\]
The very same map takes the shell of squared length $2m$ in
\eqref{shell} onto the fixed part of the Leech shell of squared
length $6m$. In particular, on writing $P(v)=v_1\cdots v_8$ in
the original Gosset coordinates, we obtain
\[
             \tau(m)=2\!\!\!\sum_{\substack{y\in\La^g\\y^2=6m}}
                              P(\iota^{-1}y).
\]
For example, when $m=1$ the summation is over the $240$ images
of the Gosset roots, each of squared length six.
The restriction to fixed vectors and the transport of the weight
are essential to this interpretation.

\section*{Acknowledgment}
The author used OpenAI's ChatGPT in developing the proofs, checking
the constructions and preparing the manuscript.

\end{document}